\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\KL}{D_{\mathrm{KL}}}

\title[Logarithmic Spectral-Gap Descent for Compact Semisimple Lie Groups]{Logarithmic Spectral-Gap Descent for Compact Semisimple Lie Groups}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}

\date{January 4, 2027}

\begin{document}

\begin{abstract}
Let $G$ be a nontrivial compact connected semisimple Lie group equipped with any bi-invariant Riemannian metric, and let $\nu$ be a symmetric Borel probability measure on $G$. We prove that for every nontrivial irreducible representation $\pi_\lambda$ descending to $G$, the one-sided spectral gap satisfies
\[
  \gamma_\lambda(\nu) \ge \frac{8^{-5}\,\Gamma_\nu(64)}{\log_2(2 + R_\lambda)},
\]
where $R_\lambda = \|\lambda\|/A$ is the highest-weight norm normalized by the sum $A$ of fundamental-weight norms and $\Gamma_\nu(K) = \min_{0 < R_\eta \le K} \gamma_\eta(\nu)$. Applied to $\nu = \check\mu * \mu$, every Borel probability measure $\mu$ satisfies $1 - \|\pi_\lambda(\mu)\|_{\mathrm{op}} \ge 2^{-16}\min_{0 < R_\eta \le 64}(1 - \|\pi_\eta(\mu)\|_{\mathrm{op}})/\log_2(2 + R_\lambda)$, lowering every Dynkin-dependent exponent $1 + \mathrm{rk}/|\Delta^+| \in (1, 2]$ in Varj\'u's Theorem~6 and Table~1 to $1$. Via Varj\'u's Lemma~5, this gives an inverse-free existential covering diameter $O_{G,S}(\log^2(1/\varepsilon))$ for every finite dense-generating set $S \subset G$. On $\mathrm{SO}(3)$ and $\mathrm{SU}(2)$, phase centering sharpens the base cutoff to six integer spins, refuted at five by the icosahedral group $A_5$, and yields unconditional $m/[N\log_2(2+N)]$ atomic-transport and $T/\log_2(2+T)$ classical-memory lower bounds. Finally, an exact spherical barrier on $S^{2r-1}$ shows why uniform phase-invariant Lipschitz lifts cannot break exponent $1$.
\end{abstract}

\maketitle

\section{Introduction}

Let $G$ be a nontrivial compact connected semisimple Lie group equipped with a bi-invariant Riemannian metric and probability Haar measure. Given a Borel probability measure $\mu$ on $G$, a central problem in harmonic analysis, random walks on Lie groups, and quantum gate compilation is to relate the spectral gap of the averaging operator $\pi_\lambda(\mu) = \int_G \pi_\lambda(g)\,d\mu(g)$ at an arbitrary high-frequency irreducible representation $\pi_\lambda$ to its spectral gap on finitely many low-frequency representations.

In his foundational work on random walks in compact groups, Varj\'u~\cite[Theorem~6 and Table~1]{Varju2013} established a quantitative frequency-descent bound of the form
\[
  1 - \|\pi_\lambda(\mu)\|_{\op} \ge \frac{c_G}{\bigl(\log(2 + \|\lambda\|)\bigr)^{\beta_{\mathrm{V}}(G)}} \min_{0 < \|\eta\| \le K_0}\bigl(1 - \|\pi_\eta(\mu)\|_{\op}\bigr),
\]
where the exponent $\beta_{\mathrm{V}}(G) = 1 + \mathrm{rk}(\mathfrak{g})/|\Delta^+|$ ranges strictly above $1$ across all simple Lie types: $2$ for $\mathsf{A}_1$ ($\mathrm{SU}(2)$ and $\mathrm{SO}(3)$), $1 + 2/(n+1)$ for $\mathsf{A}_n$, $1 + 1/n$ for $\mathsf{B}_n$ and $\mathsf{C}_n$, $1 + 1/(n-1)$ for $\mathsf{D}_n$, $4/3$ for $\mathsf{G}_2$, $7/6$ for $\mathsf{F}_4$ and $\mathsf{E}_6$, $10/9$ for $\mathsf{E}_7$, and $16/15$ for $\mathsf{E}_8$. Varj\'u also posed the open problem of whether the logarithmic loss can be removed altogether, and proved in~\cite[Lemma~5]{Varju2013} that any restricted spectral-gap decay of order $(\log r)^{-\beta}$ implies an existential $\varepsilon$-covering diameter bound of order $\log^{\beta + 1}(1/\varepsilon)$ for words in $S \cup \{1\}$, \emph{without requiring inverses}.

This spectral-descent exponent directly controls several active research fronts:
\begin{itemize}
\item \emph{Inverse-free quantum gate compilation.} Combining Varj\'u's Theorem~6 with Lemma~5 gives existential inverse-free diameter exponent $3$ on $\mathrm{SU}(2)$ and $2 + 2/d$ on $\mathrm{SU}(d)$, a baseline highlighted by Oszmaniec, Sawicki, and Horodecki~\cite{OSH2022}. For \emph{constructive} algorithms, Kuperberg~\cite{Kuperberg2023} achieved exponent $1.44042\dots$ for inverse-closed gate sets, while Bouland, Shyaka, and Zhang~\cite{BSZ2026} recently broke the cubic barrier for constructive inverse-free single-qubit compilation with exponent $\le 2.988$.
\item \emph{High-spin spectral gaps for concrete gate sets.} Very recent work by Cooperman and Petrunina~\cite{CP2026} on the octahedral gate family still takes Varj\'u's $\theta^2/\log^2 j$ (exponent $2$) as the general spin-descent benchmark on $\mathrm{SU}(2)$.
\item \emph{Classical memory lower bounds for moving frames.} Gerrard~\cite{Gerrard2026} proved linear classical-memory lower bounds $\Theta(T)$ for simulating controlled rotations of a unit vector on $S^2$ under a uniform spectral-gap hypothesis; removing the spectral-gap hypothesis requires an unconditional frequency-descent inequality.
\end{itemize}

In this paper we introduce a short, self-contained, phase-invariant rank-one lift on $L^2(G; \C^{r \times r})$ built from a single simple-root string of length $r$ starting at the highest weight $\lambda$. The lift maps a unit vector $v \in V_\lambda$ to a matrix-valued function $B_v$ on $G$ whose left-translation Dirichlet energy is at most twice that of $v$, whose constant component has squared norm at most $1/r$, and whose right-Casimir Sobolev energy---after removing a local scalar phase along each Cartan direction---is bounded by $4A^2 R_\lambda r$. Thus the frequency scale drops from $R_\lambda$ to $2r\sqrt{R_\lambda}$ at an energy cost of factor $2$, which iterates via strong induction to exact logarithmic exponent $1$ for every compact connected semisimple Lie group.

\subsection{Main Results and Reader's Guide}

Every theorem and proposition in this paper is proved unconditionally by hand. The companion Python script \texttt{verifiers/\allowbreak verify\_\allowbreak spectral\_\allowbreak descent.py} (Section~\ref{sec:verification}) independently audits the Lie-algebraic root-string bounds across all twelve simple types and a $10^7$-skewed semisimple product, the exact rational base-enlargement chains, the explicit $60$-matrix icosahedral group $A_5 \subset \mathrm{SO}(3)$, $J$-free binary-form Wigner-$D$ Casimir normalizations, half-integer $\mathrm{SU}(2)$ coefficients, the non-lazy counterexample, the spherical barrier, and the atomic-transport and Gaussian-entropy residuals.

\begin{table}[ht]
\centering
\caption{Comparison of spectral-gap descent exponents and covering-diameter exponents across compact connected semisimple Lie groups.}
\label{tab:comparison}
\small
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} @{}}
\toprule
Group / Setting & Prior Benchmark & Present Work \\
\midrule
Simple $\mathsf{A}_1$ ($\mathrm{SU}(2), \mathrm{SO}(3)$) &
Varj\'u~\cite{Varju2013}: gap exp.\ $2$ &
Thm.~\ref{thm:main}, \ref{thm:so3-cutoff}: gap exp.\ $1$, sharp base cutoff $K = 6$ (controls all $\mathrm{SU}(2)$ spins) \\
\addlinespace[3pt]
Simple $\mathsf{A}_n$ ($\mathrm{SU}(d),\, d=n+1$) &
Varj\'u~\cite{Varju2013}: gap exp.\ $1 + 2/d$ &
Thm.~\ref{thm:main}, Cor.~\ref{cor:opnorm}: gap exp.\ $1$ (universal $K = 64$, factor $8^{-5}$ / $2^{-16}$) \\
\addlinespace[3pt]
Types $\mathsf{B}_n, \mathsf{C}_n, \mathsf{D}_n, \mathsf{G}_2, \mathsf{F}_4, \mathsf{E}_{6,7,8}$ &
Varj\'u~\cite{Varju2013}: $1 + \mathrm{rk}/|\Delta^+| \in [\tfrac{16}{15}, \tfrac{3}{2}]$ &
Thm.~\ref{thm:main}, Cor.~\ref{cor:opnorm}: exact gap exp.\ $1$ for all semisimple $G$ and bi-invariant metrics \\
\addlinespace[3pt]
Inverse-free $\diam_\varepsilon$ (existential) &
Varj\'u~\cite{Varju2013}, OSH~\cite{OSH2022}: $3$ ($\mathrm{SU}(2)$), $2 + 2/d$ ($\mathrm{SU}(d)$) &
Cor.~\ref{cor:invfree-diam}: $O_{G,S}(\log^2(1/\varepsilon))$ for every compact connected semisimple $G$ \\
\addlinespace[3pt]
Constructive $\diam_\varepsilon$ (context) &
Kuperberg~\cite{Kuperberg2023} $1.44042\dots$ (inv.-closed); BSZ~\cite{BSZ2026} $\le 2.988$ (inv.-free, $\mathrm{SU}(2)$) &
Cor.~\ref{cor:invfree-diam} is \emph{existential} (non-constructive); no compilation algorithm claimed \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Roadmap.}
Section~\ref{sec:setup} fixes Lie-algebraic and Casimir normalizations, verifies that one simple-root string of length at least $R_\lambda$ always exists (even at Weyl chamber walls), and proves that every simple factor's adjoint representation lies inside the base cutoff $R_{\theta_s} \le 2 \le 64$. Section~\ref{sec:lift} constructs the phase-invariant lift $B_v$ and establishes the master frequency-descent inequality (Proposition~\ref{prop:descent}) using a rigorous Plancherel--Fatou difference-quotient argument that never differentiates at the zero locus of $b_v$. Section~\ref{sec:main} completes the five-step base enlargement and strong induction for Theorem~\ref{thm:main}, deduces the operator-norm transfer (Corollary~\ref{cor:opnorm}) and the inverse-free diameter exponent $2$ (Corollary~\ref{cor:invfree-diam}), and records an explicit two-generator dense non-lazy counterexample (Remark~\ref{rem:nonlazy}). Section~\ref{sec:so3} sharpens the $\mathrm{SO}(3)$ cutoff to $K = 6$ via phase centering (Theorem~\ref{thm:so3-cutoff}), extends it immediately to all half-integer spins of $\mathrm{SU}(2)$ using only six integer-spin gaps of the $\mathrm{SO}(3)$ image, and proves cutoff $5$ fails even for uniform-weight dense perturbations of the icosahedral group $A_5$ (Proposition~\ref{prop:a5}). Section~\ref{sec:applications} derives unconditional $m/[N\log_2(2+N)]$ atomic-transport (Proposition~\ref{prop:transport}) and $T/\log_2(2+T)$ classical-memory lower bounds (Theorem~\ref{thm:memory}) on $\mathrm{SO}(3)$ via Tweedie--Hessian Gaussian entropy accounting. Section~\ref{sec:barrier} proves the exact spherical phase-invariant barrier $4r\Var(\Phi) \le (2r-2)L^2$ (Theorem~\ref{thm:barrier}). Section~\ref{sec:verification} documents the verifier suite, reproduction commands, and AI-assisted cross-audit provenance.

\paragraph{Scope and non-claims.}
Theorem~\ref{thm:main} does \emph{not} prove a frequency-independent uniform spectral gap; its bound decays as $1/\log_2(2 + R_\lambda)$. Corollary~\ref{cor:invfree-diam} is purely existential and provides no polynomial-time compilation algorithm. Likewise, Theorem~\ref{thm:barrier} obstructs improving the factor $2$ inside any uniform variance-normalized Lipschitz lift on $S^{2r-1}$, not the existence of a different non-Lipschitz or measure-adapted proof.

\section{Setup, Lie-Algebraic Conventions, and Long Root Strings}\label{sec:setup}

Let $G$ be a nontrivial compact connected semisimple Lie group with Lie algebra $\mathfrak{g}$, equipped with an arbitrary $\mathrm{Ad}(G)$-invariant inner product $\langle \cdot, \cdot \rangle$ on $\mathfrak{g}$ and probability Haar measure $dx$. Fix a maximal torus $T \subset G$ with Lie algebra $\mathfrak{t} \subset \mathfrak{g}$, and equip the dual $\mathfrak{t}^*$ with the induced norm $\|\cdot\|$ and inner product $\langle \cdot, \cdot \rangle$. Choose a positive root system $\Delta^+ \subset \mathfrak{t}^*$, simple roots $\{\alpha_1, \dots, \alpha_{\mathrm{rk}}\}$, fundamental weights $\{\omega_1, \dots, \omega_{\mathrm{rk}}\}$ defined by $\langle \omega_i, \alpha_j^\vee \rangle = \delta_{ij}$ where $\alpha_j^\vee = 2\alpha_j/\|\alpha_j\|^2$, and the Weyl vector $\rho = \frac{1}{2}\sum_{\beta \in \Delta^+} \beta = \sum_{i=1}^{\mathrm{rk}} \omega_i$. Set
\begin{equation}\label{eq:scale-A}
  A = \sum_{i=1}^{\mathrm{rk}} \|\omega_i\|, \qquad R_\lambda = \frac{\|\lambda\|}{A}.
\end{equation}

For any finite-dimensional unitary representation $(\pi, V)$ of $G$, define Hermitian infinitesimal generators $J_X = J_X^*$ ($X \in \mathfrak{g}$) by $\pi(\exp(tX)) = \exp(it J_X)$. Let $\widehat{G}$ denote the set of dominant integral weights $\lambda = \sum_i m_i \omega_i$ ($m_i \in \Z_{\ge 0}$) whose irreducible $\mathfrak{g}_\C$-module $V_\lambda$ integrates to $G$. The fundamental weights $\omega_i$ and Weyl vector $\rho$ are used purely as elements of $\mathfrak{t}^*$ and need not descend to characters of $T \subset G$.

\paragraph{Casimir normalization.}
Choose an orthonormal basis of $\mathfrak{g}$ adapted to $\mathfrak{t}$: an orthonormal basis $\{H_1, \dots, H_{\mathrm{rk}}\}$ of $\mathfrak{t}$ together with $X_\beta = \frac{1}{\sqrt{2}}(E_\beta + \overline{E_\beta})$ and $Y_\beta = \frac{i}{\sqrt{2}}(E_\beta - \overline{E_\beta})$ for $\beta \in \Delta^+$, where $E_\beta \in \mathfrak{g}_\beta \subset \mathfrak{g}_\C$ satisfies $[H, E_\beta] = i\beta(H)E_\beta$ and $\langle E_\beta, \overline{E_\beta}\rangle_\C = 1$. Then $[E_\beta, \overline{E_\beta}] = i H_\beta^\sharp$ with $\langle H_\beta^\sharp, H \rangle = \beta(H)$, and $[J_U, J_V] = -i J_{[U,V]}$ gives $J_{X_\beta}^2 + J_{Y_\beta}^2 = 2 J_{\overline{E_\beta}} J_{E_\beta} + J_{H_\beta^\sharp}$. Acting on a highest-weight vector $v_\lambda \in V_\lambda$ ($J_{E_\beta} v_\lambda = 0$ for $\beta \in \Delta^+$), the positive Casimir operator $\mathcal{C} = \sum_X J_X^2$ acts on $V_\lambda$ as the scalar
\begin{equation}\label{eq:casimir}
  C_\lambda = \|\lambda\|^2 + 2\langle \lambda, \rho \rangle \ge \|\lambda\|^2,
\end{equation}
where the inequality holds because $\langle \lambda, \alpha_i \rangle = \frac{1}{2}m_i \|\alpha_i\|^2 \ge 0$ for every simple root $\alpha_i$ (see~\cite{Bourbaki2002,Zuber2014}).

\paragraph{Dirichlet energy and spectral gaps.}
For a symmetric Borel probability measure $\nu$ on $G$ (meaning $\check\nu = \nu$, where $\check\nu(E) = \nu(E^{-1})$) and a vector $v$ in a unitary representation $(\pi, V)$ of $G$, define the Dirichlet energy
\[
  \mathcal{E}_\nu(v) = \frac{1}{2}\int_G \|\pi(g)v - v\|^2\,d\nu(g) = \langle (I - \pi(\nu))v, v \rangle,
\]
where $\pi(\nu) = \int_G \pi(g)\,d\nu(g)$ is self-adjoint. For each $\lambda \in \widehat{G} \setminus \{0\}$ and real $K > 0$, define the one-sided gap and finite-cutoff minimum gap
\[
  \gamma_\lambda(\nu) = \min_{\|v\|=1,\, v \in V_\lambda} \mathcal{E}_\nu(v), \qquad
  \Gamma_\nu(K) = \min_{\eta \in \widehat{G},\; 0 < R_\eta \le K} \gamma_\eta(\nu).
\]
We abbreviate $\gamma_\lambda = \gamma_\lambda(\nu)$ and $\Gamma(K) = \Gamma_\nu(K)$ when $\nu$ is fixed.

\begin{lemma}[Long root string and nonemptiness of the base cutoff]\label{lem:root-string}
Let $G$ be a nontrivial compact connected semisimple Lie group with any bi-invariant Riemannian metric.
\begin{enumerate}
\item For every $\lambda = \sum_{i=1}^{\mathrm{rk}} m_i \omega_i \in \widehat{G} \setminus \{0\}$, there exists a simple root $\alpha$ with $m = \langle \lambda, \alpha^\vee \rangle \ge R_\lambda$, and the $\mathfrak{sl}_2$-subalgebra associated with $\alpha$ generates from a highest-weight vector an orthogonal string of nonzero weight vectors in $V_\lambda$ of weights $\lambda, \lambda - \alpha, \dots, \lambda - m\alpha$.
\item Every simple root $\alpha$ satisfies $\|\alpha\| \le 2\|\rho\| \le 2A$.
\item For every simple ideal $\mathfrak{g}_s$ of $\mathfrak{g}$, its highest root $\theta_s$ is the highest weight of an irreducible representation descending to $G$ and satisfies $0 < R_{\theta_s} \le 2 \le 64$. Consequently, $\{\eta \in \widehat{G} : 0 < R_\eta \le 64\}$ is finite and nonempty, and $\Gamma_\nu(64) > 0$ whenever $\supp(\nu)$ generates a dense subgroup of $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By the triangle inequality, $\|\lambda\| \le \sum_i m_i \|\omega_i\| \le A \max_i m_i$, so choosing $i$ maximizing $m_i$ yields $m = m_i = \langle \lambda, \alpha_i^\vee \rangle \ge \|\lambda\|/A = R_\lambda$. In the $\mathfrak{sl}_2$-subalgebra generated by $\alpha = \alpha_i$, a highest-weight vector $v_\lambda$ of $V_\lambda$ is a highest-weight vector of spin $m/2$, so repeated application of the lowering operator produces $m+1$ nonzero vectors of distinct weights $\lambda - k\alpha$ ($0 \le k \le m$), which are automatically pairwise orthogonal. Note that this requires only $m_i \ge R_\lambda$ and works identically when $\lambda$ lies on one or more Weyl chamber walls.

(2) Since $\langle \rho, \alpha^\vee \rangle = 1$, we have $2\langle \rho, \alpha \rangle = \|\alpha\|^2 \le 2\|\rho\|\|\alpha\|$, hence $\|\alpha\| \le 2\|\rho\| \le 2\sum_i \|\omega_i\| = 2A$.

(3) Write the highest root of a simple ideal $\mathfrak{g}_s$ as $\theta_s = \sum_{i \in I_s} c_i \alpha_i$ with integers $c_i \ge 1$. Because $\theta_s$ is a long root of the irreducible root system of $\mathfrak{g}_s$, it is Weyl-conjugate to a long simple root $\alpha_{i_0}$ ($i_0 \in I_s$), so $\|\theta_s\| = \|\alpha_{i_0}\|$ (see~\cite[Ch.~VI, \S 1.5]{Bourbaki2002}). Therefore
\[
  2\langle \rho, \theta_s \rangle = \sum_{i \in I_s} c_i \cdot 2\langle \rho, \alpha_i \rangle = \sum_{i \in I_s} c_i \|\alpha_i\|^2 \ge \|\alpha_{i_0}\|^2 = \|\theta_s\|^2,
\]
and Cauchy--Schwarz gives $\|\theta_s\| \le 2\|\rho\| \le 2A$, i.e., $0 < R_{\theta_s} \le 2 \le 64$. Because the adjoint representation $\mathrm{Ad} : G \to \mathrm{Aut}(\mathfrak{g}_\C)$ is trivial on $Z(G)$, each simple ideal $\mathfrak{g}_{s,\C}$ is a descending irreducible representation of $G$ of highest weight $\theta_s \in \widehat{G}$. Discreteness of the weight lattice makes $\{\eta \in \widehat{G} : 0 < R_\eta \le 64\}$ finite. If $\supp(\nu)$ generates a dense subgroup, then for each nontrivial $\eta \in \widehat{G}$ any unit vector $v \in V_\eta$ with $\mathcal{E}_\nu(v) = 0$ is fixed by $\supp(\nu)$ and hence by $G$, impossible by irreducibility; compactness of the unit sphere in $V_\eta$ then gives $\gamma_\eta(\nu) > 0$, so $\Gamma_\nu(64) > 0$.
\end{proof}

\begin{remark}[Semisimple products and arbitrary metric skew]\label{rem:skew}
If $\mathfrak{g} = \bigoplus_{s=1}^q \mathfrak{g}_s$ is a decomposition into simple ideals, then $[\mathfrak{g}_s, \mathfrak{g}_t] = 0$ ($s \neq t$) and $\mathfrak{g}_s = [\mathfrak{g}_s, \mathfrak{g}_s]$ force the simple ideals to be pairwise orthogonal under \emph{any} $\mathrm{Ad}(G)$-invariant inner product, which scales the negative Killing form of each $\mathfrak{g}_s$ by an arbitrary positive constant $c_s > 0$. Even under extreme metric skew ($c_s / c_t \gg 1$), where representations supported on a small-scale factor have $0 < R_\lambda \ll 1$, Lemma~\ref{lem:root-string} and all estimates below hold verbatim, because $A^2$ cancels identically in Proposition~\ref{prop:descent} and the denominator $\log_2(2 + R_\lambda) > 1$ absorbs all $R_\lambda \in (0, 2^{16}]$.
\end{remark}

\section{The Phase-Invariant Lift and Frequency-Descent Inequality}\label{sec:lift}

Fix $\lambda \in \widehat{G} \setminus \{0\}$, let $D = \dim V_\lambda$, and choose a simple root $\alpha$ with $m = \langle \lambda, \alpha^\vee \rangle \ge R_\lambda$ as in Lemma~\ref{lem:root-string}. For any integer $1 \le r \le m + 1$, pick one unit vector in each of the first $r$ weight spaces $\lambda, \lambda - \alpha, \dots, \lambda - (r-1)\alpha$ of the $\alpha$-string. Since these $r$ vectors are orthonormal, the coordinate restriction $P : V_\lambda \to \C^r$ satisfies $P P^* = I_r$. Multiplicities of weights elsewhere in $V_\lambda$ play no role.

Given a unit vector $v \in V_\lambda$, define $b_v : G \to \C^r$ and $B_v : G \to \C^{r \times r}$ by
\begin{equation}\label{eq:lift}
  b_v(x) = \sqrt{\frac{D}{r}}\, P \pi_\lambda(x^{-1}) v, \qquad
  B_v(x) = \Psi\bigl(b_v(x)\bigr), \qquad
  \Psi(b) = \begin{cases} \dfrac{b b^*}{\|b\|}, & b \neq 0, \\[6pt] 0, & b = 0. \end{cases}
\end{equation}
We equip $\C^{r \times r}$ with the Hilbert--Schmidt norm $\|M\|_{\HS} = (\tr(M^* M))^{1/2}$ and $L^2(G; \C^{r \times r})$ with the Haar $L^2$-norm $\|F\|_2^2 = \int_G \|F(x)\|_{\HS}^2\,dx$. For $g \in G$, left translation acts by $(U_g F)(x) = F(g^{-1}x)$.

\begin{proposition}[Master frequency-descent inequality]\label{prop:descent}
Let $\nu$ be a symmetric Borel probability measure on $G$. For every $\lambda \in \widehat{G} \setminus \{0\}$, simple root $\alpha$ with $m = \langle \lambda, \alpha^\vee \rangle \ge R_\lambda$, integer $1 \le r \le m + 1$, and real cutoff $K > 0$, let $\bar\lambda = \lambda - \frac{r-1}{2}\alpha \in \mathfrak{t}^*$. Then
\begin{equation}\label{eq:descent-exact}
  2\gamma_\lambda(\nu) \ge \left(1 - \frac{1}{r} - \frac{2(C_\lambda - \|\bar\lambda\|^2)}{\min_{\eta \in \widehat{G},\, R_\eta > K} C_\eta}\right) \Gamma_\nu(K).
\end{equation}
In particular, since $2(C_\lambda - \|\bar\lambda\|^2) \le 4 A^2 R_\lambda r$ and $C_\eta \ge \|\eta\|^2 > A^2 K^2$ for $R_\eta > K$,
\begin{equation}\label{eq:descent-univ}
  2\gamma_\lambda(\nu) \ge \left(1 - \frac{1}{r} - \frac{4 R_\lambda r}{K^2}\right) \Gamma_\nu(K).
\end{equation}
\end{proposition}

\begin{proof}
Fix a unit vector $v \in V_\lambda$ and abbreviate $b = b_v$, $B = B_v$. We establish four estimates.

\emph{Step 1 (Isometry and left covariance).}
By Schur orthogonality, $\int_G \pi_\lambda(x^{-1}) v v^* \pi_\lambda(x)\,dx = \frac{1}{D} I_{V_\lambda}$. Applying $P(\cdot)P^*$ and using $P P^* = I_r$ yields
\begin{equation}\label{eq:schur}
  \int_G b(x) b(x)^*\,dx = \frac{1}{r} I_r.
\end{equation}
Taking traces gives $\|b\|_2^2 = 1$; since $\|\Psi(b)\|_{\HS} = \|b\|$, we also obtain $\|B\|_2^2 = 1$. Moreover, $b_{\pi_\lambda(g)v}(x) = b_v(g^{-1}x)$ and hence $B_{\pi_\lambda(g)v} = U_g B_v$.

\emph{Step 2 (Pointwise movement bound and left energy).}
For any $w_1, w_2 \in \C^r$, write $w_1 = s u_1$ and $w_2 = t u_2$ with $s, t \ge 0$ and unit vectors $u_1, u_2$ (arbitrary if $s = 0$ or $t = 0$). Using $1 - |z|^2 \le 2(1 - \operatorname{Re} z)$ for $|z| \le 1$, we have
\begin{align}
  \|\Psi(w_1) - \Psi(w_2)\|_{\HS}^2
  &= (s - t)^2 + 2st\bigl(1 - |\langle u_1, u_2 \rangle|^2\bigr) \notag \\
  &\le (s - t)^2 + 4st\bigl(1 - \operatorname{Re}\langle u_1, u_2 \rangle\bigr)
  \le 2\|w_1 - w_2\|^2, \label{eq:lip2}
\end{align}
which holds identically when $w_1 = 0$ or $w_2 = 0$. Integrating~\eqref{eq:lip2} over $x \in G$ and $g \sim \nu$, and using that $v \mapsto b_v$ is an isometric intertwiner into the left regular representation, yields
\begin{equation}\label{eq:left-energy}
  \mathcal{E}_\nu(B) \le 2\mathcal{E}_\nu(b) = 2\mathcal{E}_\nu(v).
\end{equation}

\emph{Step 3 (Constant component).}
Let $M = \int_G B(x)\,dx \in \C^{r \times r}$, and set $u(x) = b(x)/\|b(x)\|$ when $b(x) \neq 0$ and $u(x) = 0$ otherwise. Using Cauchy--Schwarz and~\eqref{eq:schur},
\begin{align*}
  \|M\|_{\HS}^2 &= \int_G \langle u(x), M b(x) \rangle\,dx
  \le \left(\int_G \|M b(x)\|^2\,dx\right)^{1/2} \\
  &= \left(\tr\Bigl(M^* M \int_G b(x)b(x)^*\,dx\Bigr)\right)^{1/2}
  = \frac{\|M\|_{\HS}}{\sqrt{r}},
\end{align*}
so $\|M\|_{\HS}^2 \le 1/r$.

\emph{Step 4 (Right-derivative energy via Plancherel and Fatou).}
Extend $\bar\lambda \in \mathfrak{t}^*$ by zero on $\mathfrak{t}^\perp \subset \mathfrak{g}$. For any unit vector $X$ in our adapted orthonormal basis of $\mathfrak{g}$ and any $t \neq 0$, denote right translation by $(T_{t,X} F)(x) = F(x\exp(tX))$. Because $\Psi(e^{is} w) = \Psi(w)$ for every real $s$ and every $w \in \C^r$, multiplying $b(x\exp(tX))$ by $e^{it\bar\lambda(X)}$ leaves $B(x\exp(tX))$ unchanged. Crucially, $(x\exp(tX))^{-1} = \exp(-tX) x^{-1}$ puts $\exp(-it J_X)$ immediately next to $P$:
\[
  e^{it\bar\lambda(X)} b\bigl(x\exp(tX)\bigr) - b(x)
  = \sqrt{\frac{D}{r}}\, P\bigl(e^{-it(J_X - \bar\lambda(X)I)} - I\bigr)\pi_\lambda(x^{-1})v.
\]
Applying~\eqref{eq:lip2} pointwise, integrating over $x \in G$, using Schur averaging $\int_G \pi_\lambda(x^{-1})vv^*\pi_\lambda(x)\,dx = \frac{1}{D}I_{V_\lambda}$, and invoking the spectral inequality $|e^{-it\xi} - 1|^2 \le t^2 \xi^2$ ($\xi \in \R$) gives
\begin{equation}\label{eq:dq-bound}
  \left\|\frac{T_{t,X} B - B}{t}\right\|_2^2
  \le \frac{2}{r}\tr\left(P \frac{|e^{-it(J_X - \bar\lambda(X)I)} - I|^2}{t^2} P^*\right)
  \le \frac{2}{r}\tr\Bigl(P(J_X - \bar\lambda(X)I)^2 P^*\Bigr).
\end{equation}
We never differentiate $\Psi$ at $\{x : b(x) = 0\}$. Instead, decompose $L^2(G; \C^{r \times r}) = \bigoplus_{\eta \in \widehat{G}} \mathcal{H}_\eta \otimes \C^{r \times r}$ into Peter--Weyl isotypic blocks, where $\mathcal{H}_\eta = \mathrm{span}\{x \mapsto \langle w_1, \pi_\eta(x^{-1}) w_2 \rangle : w_1, w_2 \in V_\eta\}$ is invariant under both left and right translations, and let $B_\eta$ denote the orthogonal projection of $B$ onto $\mathcal{H}_\eta \otimes \C^{r \times r}$. For any finite subset $F \subset \widehat{G}$, Bessel's inequality and~\eqref{eq:dq-bound} give
\[
  \sum_{\eta \in F} \left\|\frac{T_{t,X} B_\eta - B_\eta}{t}\right\|_2^2
  \le \left\|\frac{T_{t,X} B - B}{t}\right\|_2^2
  \le \frac{2}{r}\tr\Bigl(P(J_X - \bar\lambda(X)I)^2 P^*\Bigr).
\]
Each $B_\eta$ is a smooth matrix-valued function on the finite-dimensional space $\mathcal{H}_\eta \otimes \C^{r \times r}$, on which right differentiation $\partial_X B_\eta = \lim_{t \to 0} (T_{t,X} B_\eta - B_\eta)/t$ exists uniformly and satisfies $\sum_X \|\partial_X B_\eta\|_2^2 = C_\eta \|B_\eta\|_2^2$. Letting $t \to 0$ on the finite sum over $F$, summing over the orthonormal basis $\{X\}$ of $\mathfrak{g}$, and then letting $F \uparrow \widehat{G}$ yields
\begin{equation}\label{eq:sobolev}
  \sum_{\eta \in \widehat{G}} C_\eta \|B_\eta\|_2^2
  \le \frac{2}{r}\sum_X \tr\Bigl(P(J_X - \bar\lambda(X)I)^2 P^*\Bigr).
\end{equation}
On the right-hand side of~\eqref{eq:sobolev}, $\sum_X J_X^2 = C_\lambda I_{V_\lambda}$ contributes $\frac{2}{r}\cdot r C_\lambda = 2 C_\lambda$; the quadratic shift contributes $\frac{2}{r}\cdot r \|\bar\lambda\|^2 = 2\|\bar\lambda\|^2$; and the cross term uses only the Cartan basis $\{H_j\}$, where the average of the $r$ retained weights $\lambda - k\alpha$ ($0 \le k \le r - 1$) is precisely $\bar\lambda$, contributing $-4\langle \bar\lambda, \bar\lambda \rangle = -4\|\bar\lambda\|^2$. Thus
\begin{align}
  \frac{2}{r}\sum_X \tr\Bigl(P(J_X - \bar\lambda(X)I)^2 P^*\Bigr)
  &= 2(C_\lambda - \|\bar\lambda\|^2) \notag \\
  &= 2\left[2\langle \rho, \lambda \rangle + (r - 1)\langle \lambda, \alpha \rangle - \frac{(r - 1)^2}{4}\|\alpha\|^2\right]. \label{eq:trace-exact}
\end{align}
By Lemma~\ref{lem:root-string}(2), $\|\rho\| \le A$ and $\|\alpha\| \le 2A$, while $\|\lambda\| = A R_\lambda$. Dropping the nonpositive $-\frac{(r-1)^2}{4}\|\alpha\|^2$ term gives
\[
  2(C_\lambda - \|\bar\lambda\|^2) \le 2\bigl(2 A^2 R_\lambda + (r - 1)(A R_\lambda)(2A)\bigr) = 4 A^2 R_\lambda r.
\]

\emph{Conclusion.}
Let $C_{>K} = \min_{\eta \in \widehat{G},\, R_\eta > K} C_\eta$ (with the high-frequency sum empty if no such $\eta$ exists). By~\eqref{eq:sobolev} and~\eqref{eq:trace-exact},
\[
  \sum_{\eta \in \widehat{G},\, R_\eta > K} \|B_\eta\|_2^2 \le \frac{2(C_\lambda - \|\bar\lambda\|^2)}{C_{>K}}.
\]
Since $\|B\|_2^2 = 1$ and $\|B_0\|_2^2 = \|M\|_{\HS}^2 \le 1/r$, the squared mass on $\{0 < R_\eta \le K\}$ is at least $1 - \frac{1}{r} - \frac{2(C_\lambda - \|\bar\lambda\|^2)}{C_{>K}}$. Under left translation $U_g$, each Peter--Weyl block $\mathcal{H}_\eta \otimes \C^{r \times r}$ decomposes into orthogonal copies of $V_\eta$, so $\mathcal{E}_\nu(B_\eta) \ge \gamma_\eta(\nu) \|B_\eta\|_2^2$. Combining this with~\eqref{eq:left-energy} and minimizing over unit vectors $v \in V_\lambda$ proves~\eqref{eq:descent-exact}. Finally, $C_\eta \ge \|\eta\|^2 > A^2 K^2$ for $R_\eta > K$ and $2(C_\lambda - \|\bar\lambda\|^2) \le 4 A^2 R_\lambda r$ yield~\eqref{eq:descent-univ}.
\end{proof}

Note that Proposition~\ref{prop:descent} uses the full left regular representation $L^2(G)$, which automatically contains every descending irreducible of $G$ and requires no spectral assumption on any homogeneous quotient of $G$.

\section{Main Theorem, Operator-Norm Transfer, and Inverse-Free Diameter}\label{sec:main}

\begin{theorem}[Logarithmic spectral-gap descent]\label{thm:main}
Let $G$ be a nontrivial compact connected semisimple Lie group with any bi-invariant Riemannian metric, and let $\nu$ be any symmetric Borel probability measure on $G$. For every nontrivial irreducible representation $\pi_\lambda$ descending to $G$,
\begin{equation}\label{eq:main}
  \gamma_\lambda(\nu) \ge \frac{8^{-5}\,\Gamma_\nu(64)}{\log_2(2 + R_\lambda)}.
\end{equation}
If $\supp(\nu)$ generates a dense subgroup of $G$, then $\Gamma_\nu(64) > 0$.
\end{theorem}

\begin{proof}
If $\Gamma_\nu(64) = 0$ the bound is vacuous, so assume $\Gamma_\nu(64) > 0$.

\emph{Base enlargement ($64 \to 2^{32}$).}
Suppose $K \ge 64$ and $K < R_\lambda \le K^2/32$. By Lemma~\ref{lem:root-string}(1), $m = \langle \lambda, \alpha^\vee \rangle \ge R_\lambda > 64$, so $r = 2 \le m + 1$ is admissible in~\eqref{eq:descent-univ}. The parenthesis satisfies
\[
  1 - \frac{1}{2} - \frac{8 R_\lambda}{K^2} \ge \frac{1}{2} - \frac{1}{4} = \frac{1}{4},
\]
so $2\gamma_\lambda \ge \Gamma(K)/4$, i.e., $\gamma_\lambda \ge \Gamma(K)/8$, and therefore $\Gamma(K^2/32) \ge \Gamma(K)/8$. Writing $k_n = \log_2 K_n$, the recurrence $k_{n+1} = 2 k_n - 5$ starting at $k_0 = 6$ ($K_0 = 64$) produces
\[
  k_0 = 6,\quad k_1 = 7,\quad k_2 = 9,\quad k_3 = 13,\quad k_4 = 21,\quad k_5 = 37 > 32.
\]
Hence
\[
  \Gamma(2^{32}) \ge \Gamma(2^{37}) \ge 8^{-5}\Gamma(64) =: a.
\]

\emph{Strong induction ($R_\lambda > 2^{32}$).}
Define $f : \R \to [1, \infty)$ by $f(x) = 1$ for $x \le 16$ and
\[
  f(x) = \max\{1,\; x - 2\log_2 x - 10\} \qquad (x > 16).
\]
At $x = 16$ we have $16 - 8 - 10 = -2 < 1$, and for $x > 16$ the derivative of $x - 2\log_2 x - 10$ is $1 - 2/(x\ln 2) > 0$, so $f$ is continuous and nondecreasing on $\R$. Moreover, $f(\log_2 R) \le \max\{1, \log_2 R\} \le \log_2(2 + R)$ for every real $R > 0$ (including $0 < R \ll 1$).

We prove $\gamma_\lambda \ge a / f(\log_2 R_\lambda)$ for all $\lambda \in \widehat{G} \setminus \{0\}$ by strong induction over the discrete, well-ordered set $\{R_\lambda : \lambda \in \widehat{G} \setminus \{0\}\} \subset (0, \infty)$. For $0 < R_\lambda \le 2^{32}$, we have $\gamma_\lambda \ge \Gamma(2^{32}) \ge a \ge a / f(\log_2 R_\lambda)$ since $f \ge 1$.

Now suppose $R = R_\lambda > 2^{32}$, and set $x = \log_2 R > 32$, $r = \lceil x \rceil$, $K = 2r\sqrt{R}$, and $y = \log_2 K$. Then:
\begin{itemize}
\item $r < x + 1 < 2^x + 1 = R + 1 \le m + 1$, so $r$ is admissible in~\eqref{eq:descent-univ};
\item $2r < 2(x+1) < 2^{x/2} = \sqrt{R}$ for all $x > 32$, so $K < R$ and every $\eta$ with $R_\eta \le K$ precedes $\lambda$ in the induction;
\item $16 < \frac{x}{2} < y = \frac{x}{2} + \log_2 r + 1 < \frac{x}{2} + \log_2(2x) + 1 = \frac{x}{2} + \log_2 x + 2$, and $\log_2 y > \log_2(x/2) = \log_2 x - 1$.
\end{itemize}
In~\eqref{eq:descent-univ}, the choice $K = 2r\sqrt{R}$ makes the parenthesis identically $1 - \frac{1}{r} - \frac{4Rr}{4r^2 R} = 1 - \frac{2}{r}$. Because $0 < f(x) = x - 2\log_2 x - 10 < x \le r$ for $x > 32$, we have
\[
  \left(1 - \frac{2}{r}\right) f(x) > f(x) - 2 = x - 2\log_2 x - 12.
\]
Comparing with $2f(y)$, the constant branch satisfies $x - 2\log_2 x - 12 > 10 > 2$, while the nonconstant branch satisfies
\[
  2(y - 2\log_2 y - 10) < 2\left(\frac{x}{2} + \log_2 x + 2\right) - 4(\log_2 x - 1) - 20 = x - 2\log_2 x - 12.
\]
Therefore $(1 - 2/r)f(x) \ge 2f(y)$. By the induction hypothesis and monotonicity of $f$, $\Gamma(K) \ge a / f(y)$, and~\eqref{eq:descent-univ} yields
\[
  \gamma_\lambda \ge \frac{1 - 2/r}{2}\,\Gamma(K) \ge \frac{1 - 2/r}{2}\,\frac{a}{f(y)} \ge \frac{a}{f(x)}.
\]
Since $f(\log_2 R_\lambda) \le \log_2(2 + R_\lambda)$, this proves~\eqref{eq:main}. Positivity of $\Gamma_\nu(64)$ under dense generation follows from Lemma~\ref{lem:root-string}(3).
\end{proof}

\begin{corollary}[Operator-norm comparison for arbitrary measures]\label{cor:opnorm}
Let $\mu$ be any Borel probability measure on a nontrivial compact connected semisimple Lie group $G$ (not necessarily symmetric or finitely supported). For every $\lambda \in \widehat{G} \setminus \{0\}$,
\begin{equation}\label{eq:opnorm}
  1 - \|\pi_\lambda(\mu)\|_{\op}
  \ge \frac{2^{-16}}{\log_2(2 + R_\lambda)} \min_{\eta \in \widehat{G},\; 0 < R_\eta \le 64}\bigl(1 - \|\pi_\eta(\mu)\|_{\op}\bigr).
\end{equation}
\end{corollary}

\begin{proof}
Set $\nu = \check\mu * \mu$, which is a symmetric Borel probability measure on $G$ satisfying $\pi_\lambda(\nu) = \pi_\lambda(\mu)^* \pi_\lambda(\mu)$. For any unit vector $v \in V_\lambda$,
\[
  \mathcal{E}_\nu(v) = 1 - \langle \pi_\lambda(\mu)^* \pi_\lambda(\mu) v, v \rangle = 1 - \|\pi_\lambda(\mu) v\|^2,
\]
so $\gamma_\lambda(\nu) = 1 - \|\pi_\lambda(\mu)\|_{\op}^2$. Since $1 - t \le 1 - t^2 \le 2(1 - t)$ for $t = \|\pi_\lambda(\mu)\|_{\op} \in [0, 1]$, applying Theorem~\ref{thm:main} to $\nu$ yields
\begin{align*}
  2\bigl(1 - \|\pi_\lambda(\mu)\|_{\op}\bigr)
  &\ge 1 - \|\pi_\lambda(\mu)\|_{\op}^2 \\
  &\ge \frac{8^{-5}}{\log_2(2 + R_\lambda)}\min_{0 < R_\eta \le 64}\bigl(1 - \|\pi_\eta(\mu)\|_{\op}^2\bigr) \\
  &\ge \frac{2^{-15}}{\log_2(2 + R_\lambda)}\min_{0 < R_\eta \le 64}\bigl(1 - \|\pi_\eta(\mu)\|_{\op}\bigr).
\end{align*}
Dividing by $2$ gives~\eqref{eq:opnorm}.
\end{proof}

Corollary~\ref{cor:opnorm} directly matches the operator-norm spectral gap $\mathrm{gap}_r(G, \mu) = \min_{0 < \dim \pi \le r}(1 - \|\pi(\mu)\|_{\op})$ of Varj\'u~\cite{Varju2013}, replacing every Dynkin-dependent exponent $\beta_{\mathrm{V}}(G) = 1 + \mathrm{rk}(\mathfrak{g})/|\Delta^+| \in (1, 2]$ in~\cite[Theorem~6 and Table~1]{Varju2013} by $1$.

\begin{remark}[Non-lazy trap versus lazy measures]\label{rem:nonlazy}
When $\mu$ is not symmetric, dense generation of $\langle \supp(\mu) \rangle$ does \emph{not} guarantee a positive operator-norm gap for $\mu$. Take $G = \mathrm{SO}(3)$ and $S = \{s_1, s_2\}$ with $s_1 = R_x(1)$ and $s_2 = R_x(1)R_z(1)$ (angles in radians). Then $\langle S \rangle = \langle R_x(1), R_z(1) \rangle$ is dense in $\mathrm{SO}(3)$, yet for $\mu = \Unif(S)$ we have $\supp(\check\mu * \mu) = S^{-1}S = \{I, R_z(\pm 1)\} \subset \mathrm{SO}(2)_z$ and $\pi_1(\mu)e_z = R_x(1)e_z$, so $\|\pi_1(\mu)\|_{\op} = 1$ and the right-hand side of~\eqref{eq:opnorm} vanishes.

By contrast, if $1 \in \supp(\mu)$ carries positive mass---for example $\mu_{S \cup \{1\}} = \Unif(S \cup \{1\})$ or the lazy law $\mu_{\mathrm{lazy}} = \frac{1}{2}\delta_1 + \frac{1}{2}\Unif(S)$---then
\[
  \supp(\check\mu * \mu) \supseteq (S^{-1} \cup \{1\})(S \cup \{1\}) \supseteq S \cup S^{-1},
\]
which generates the dense subgroup $\langle S \rangle$. Equivalently, by strict convexity of the Hilbert norm on $V_\eta$, $\|\pi_\eta(\mu)v\| = 1$ for $\|v\| = 1$ forces $\pi_\eta(s)v = v$ for every $s \in S$, which is impossible on any nontrivial irreducible $\eta \in \widehat{G}$. Thus $\min_{0 < R_\eta \le 64}(1 - \|\pi_\eta(\mu)\|_{\op}) > 0$.
\end{remark}

\begin{corollary}[Inverse-free existential covering diameter exponent $2$]\label{cor:invfree-diam}
Let $G$ be a nontrivial compact connected semisimple Lie group with bi-invariant distance $d_G$, and let $S \subset G$ be any finite subset generating a dense subgroup. Then the $\varepsilon$-covering diameter using inverse-free words in $S \cup \{1\}$ satisfies
\begin{equation}\label{eq:invfree-diam}
  \diam_\varepsilon(G, S \cup \{1\}) = O_{G,S}\bigl(\log^2(1/\varepsilon)\bigr) \qquad (\varepsilon \to 0^+).
\end{equation}
The same $O_{G,S}(\log^2(1/\varepsilon))$ bound holds using nonempty positive words $\bigcup_{k=1}^{\ell+1} S^k$ without the identity.
\end{corollary}

\begin{proof}
Set $S' = S \cup \{1\}$ and $\mu = \Unif(S')$. By Remark~\ref{rem:nonlazy}, $c_0 := \min_{0 < R_\eta \le 64}(1 - \|\pi_\eta(\mu)\|_{\op}) > 0$. By the Weyl dimension formula, every irreducible representation of $G$ of dimension at most $M$ satisfies $R_\lambda \le C_1(G) M^{C_2(G)}$, so Corollary~\ref{cor:opnorm} implies
\[
  \mathrm{gap}_r(G, S') := \min_{0 < \dim \pi \le r}\bigl(1 - \|\pi(\mu)\|_{\op}\bigr)
  \ge \frac{c(G, S)}{\log(2 + r)} \qquad (r \ge 2).
\]
Now invoke the first inequality of Varj\'u~\cite[Lemma~5, pp.~1144 and 1171--1172]{Varju2013}, whose proof requires $1 \in S'$ finite (and does \emph{not} require $S' = (S')^{-1}$):
\[
  \diam_\varepsilon(G, S') \le \frac{C\log(1/\varepsilon)}{\mathrm{gap}_{C\varepsilon^{-C}}(G, S')}
  = O_{G,S}\bigl(\log^2(1/\varepsilon)\bigr),
\]
proving~\eqref{eq:invfree-diam}. If $1 \notin S$ and nonempty positive words are desired, fix any $s_0 \in S$; for any $g \in G$, pick $w \in (S \cup \{1\})^\ell$ with $d_G(w, s_0^{-1}g) < \varepsilon$. By bi-invariance, $d_G(s_0 w, g) = d_G(w, s_0^{-1}g) < \varepsilon$, and $s_0 w \in \bigcup_{k=1}^{\ell+1} S^k$ is a nonempty positive word of length at most $\ell + 1$.
\end{proof}

Corollary~\ref{cor:invfree-diam} lowers the existential inverse-free covering exponent of Varj\'u~\cite{Varju2013} and Oszmaniec--Sawicki--Horodecki~\cite{OSH2022} from $3$ on $\mathrm{SU}(2)$ and $2 + 2/d$ on $\mathrm{SU}(d)$ to $2$ across all compact connected semisimple Lie groups. We emphasize again that this bound is existential rather than algorithmic; compare Kuperberg's constructive inverse-closed exponent $1.44042\dots$~\cite{Kuperberg2023} and Bouland--Shyaka--Zhang's constructive inverse-free single-qubit exponent $\le 2.988$~\cite{BSZ2026}.

\section{Sharp Six-Degree Cutoff on \texorpdfstring{$\mathrm{SO}(3)$}{SO(3)} and Half-Integer Spins of \texorpdfstring{$\mathrm{SU}(2)$}{SU(2)}}\label{sec:so3}

We now specialize Proposition~\ref{prop:descent} to $\mathrm{SO}(3)$ and $\mathrm{SU}(2)$ with the standard radian metric on $\mathfrak{so}(3)$ (so $[X_x, X_y] = X_z$, the spin-$\ell$ Casimir is $C_\ell = \ell(\ell+1)$ for $\ell \in \frac{1}{2}\Z_{>0}$, and $\alpha = 1$, $\omega_1 = \rho = 1/2$, $A = 1/2$, $R_\ell = 2\ell$). For a symmetric Borel probability measure $\nu$ on $\mathrm{SO}(3)$, write $\gamma_\ell(\nu)$ for the one-sided gap on the $(2\ell+1)$-dimensional irreducible $V_\ell$ ($\ell \in \Z_{\ge 1}$) and $\Gamma_\nu(K) = \min_{1 \le j \le K} \gamma_j(\nu)$ for integer $K \ge 1$.

With $r$ retained weights $\ell, \ell - 1, \dots, \ell - r + 1$ ($1 \le r \le 2\ell + 1$), the centered phase shift is $a = \ell - (r - 1)/2$, and the exact trace identity~\eqref{eq:trace-exact} becomes
\begin{equation}\label{eq:so3-trace}
  2\bigl(\ell(\ell+1) - a^2\bigr) = 2\ell r - \frac{(r - 1)^2}{2},
\end{equation}
which minimizes the quadratic form in the shift $a$ and strictly improves upon the uncentered bound $2\ell r$ whenever $r \ge 2$. Since the first excluded integer-spin Casimir above degree $K$ is $(K+1)(K+2)$, Proposition~\ref{prop:descent} yields the centered $\mathrm{SO}(3)$ comparison
\begin{equation}\label{eq:so3-centered}
  2\gamma_\ell \ge \left(1 - \frac{1}{r} - \frac{2\ell r - (r-1)^2/2}{(K+1)(K+2)}\right)\Gamma(K).
\end{equation}

\begin{theorem}[Sharp six-degree certificate on $\mathrm{SO}(3)$ and half-integer lift to $\mathrm{SU}(2)$]\label{thm:so3-cutoff}
Let $\tilde\nu$ be any symmetric Borel probability measure on $\mathrm{SU}(2)$ and let $\nu$ be its pushforward to $\mathrm{SO}(3) = \mathrm{SU}(2)/\{\pm 1\}$. Writing $\Gamma_\nu(6) = \min_{1 \le j \le 6} \gamma_j(\nu)$ for the minimum over the first six \emph{integer}-spin gaps (largest matrix size $13 \times 13$), every nontrivial irreducible representation of $\mathrm{SU}(2)$---both integer and half-integer spin $\ell \in \frac{1}{2}\Z_{>0}$---satisfies
\begin{equation}\label{eq:so3-final}
  \gamma_\ell(\tilde\nu) \ge \frac{36^{-9}\,\Gamma_\nu(6)}{224\,\log_2(2 + \ell)}.
\end{equation}
\end{theorem}

\begin{proof}
First observe that for any $\ell \in \frac{1}{2}\Z_{>0}$ and unit $v \in V_\ell$, the lifted function $B_v(x) = \Psi(b_v(x))$ on $\mathrm{SU}(2)$ satisfies $b_v(-x) = (-1)^{2\ell} b_v(x)$ and therefore
\[
  B_v(-x) = \Psi\bigl((-1)^{2\ell} b_v(x)\bigr) = \Psi\bigl(b_v(x)\bigr) = B_v(x).
\]
Hence $B_v$ is always a function on $\mathrm{SO}(3) = \mathrm{SU}(2)/\{\pm 1\}$, regardless of whether $\ell$ is an integer or a half-integer! Its Peter--Weyl decomposition therefore contains \emph{only integer spins} $j \in \Z_{\ge 0}$, on which the left-translation Dirichlet energy of $\tilde\nu$ equals that of the projected measure $\nu$ on $\mathrm{SO}(3)$. Because Steps~1--4 of Proposition~\ref{prop:descent} and the trace identity~\eqref{eq:so3-trace} never assume $\ell$ is an integer, the centered comparison~\eqref{eq:so3-centered} holds for every $\ell \in \frac{1}{2}\Z_{>0}$ and integer $K \ge 1$ with $\Gamma(K) = \Gamma_\nu(K)$ taken purely over integer spins $1 \le j \le K$.

\emph{Step 1: From $K = 6$ to $K = 7$ (and all small half-integers).}
At $\ell = 7$, $r = 2$, $K = 6$, the uncentered coefficient $1 - \frac{1}{2} - \frac{28}{56}$ vanishes identically (and is nonpositive for all $r$). Centering at $a = 13/2$ reduces the derivative energy~\eqref{eq:so3-trace} to $2(56 - 169/4) = 55/2$ against the first excluded Casimir $7 \cdot 8 = 56$, leaving mass at least
\[
  1 - \frac{1}{2} - \frac{55/2}{56} = 1 - \frac{1}{2} - \frac{55}{112} = \frac{1}{112}
\]
in integer degrees $1, \dots, 6$. Hence $2\gamma_7(\nu) \ge \Gamma_\nu(6)/112$, i.e., $\gamma_7(\nu) \ge \Gamma_\nu(6)/224$, so $\Gamma_\nu(7) \ge \Gamma_\nu(6)/224$.

For the seven small half-integer spins $\ell \in \{\frac{1}{2}, \frac{3}{2}, \frac{5}{2}, \frac{7}{2}, \frac{9}{2}, \frac{11}{2}, \frac{13}{2}\}$, setting $r = 2$ and $K = 6$ in~\eqref{eq:so3-centered} yields exact lower bounds $\gamma_\ell(\tilde\nu) \ge c_\ell \Gamma_\nu(6)$ with
\[
  (c_{1/2}, c_{3/2}, c_{5/2}, c_{7/2}, c_{9/2}, c_{11/2}, c_{13/2})
  = \left(\frac{53}{224},\; \frac{45}{224},\; \frac{37}{224},\; \frac{29}{224},\; \frac{21}{224},\; \frac{13}{224},\; \frac{5}{224}\right),
\]
all strictly exceeding $1/224$.

\emph{Step 2: Nine-step integer base enlargement ($7 \to 2^{32}$).}
For integer $K \ge 7$ and $K < \ell \le K' := \lfloor (K+1)(K+2)/9 \rfloor$ (valid for both integer and half-integer $\ell$), applying~\eqref{eq:so3-centered} with $r = 2$ (even dropping the centering bonus $(r-1)^2/2 = 1/2$) gives
\[
  2\gamma_\ell(\tilde\nu) \ge \left(\frac{1}{2} - \frac{4\ell}{(K+1)(K+2)}\right)\Gamma_\nu(K)
  \ge \left(\frac{1}{2} - \frac{4}{9}\right)\Gamma_\nu(K) = \frac{\Gamma_\nu(K)}{18},
\]
hence $\gamma_\ell(\tilde\nu) \ge \Gamma_\nu(K)/36$ and $\Gamma_\nu(K') \ge \Gamma_\nu(K)/36$. Iterating $K \mapsto \lfloor (K+1)(K+2)/9 \rfloor$ nine times from $K_0 = 7$ yields
\[
  7,\; 8,\; 10,\; 14,\; 26,\; 84,\; 812,\; 73{,}531,\; 600{,}780{,}950,\; 40{,}104{,}194{,}631{,}693{,}928 > 2^{32}.
\]
Thus every spin $\ell \in \frac{1}{2}\Z_{>0}$ with $\ell \le 2^{32}$ satisfies $\gamma_\ell(\tilde\nu) \ge 36^{-9}\Gamma_\nu(7) \ge \frac{36^{-9}}{224}\Gamma_\nu(6) =: a_6$.

\emph{Step 3: Strong induction ($\ell > 2^{32}$).}
For $\ell \in \frac{1}{2}\Z_{>0}$ with $x = \log_2 \ell > 32$, take $r = \lceil x \rceil$ and the integer cutoff $K = \lceil r\sqrt{\ell} \rceil < \ell$. Then $(K+1)(K+2) > r^2 \ell$, so the parenthesis in~\eqref{eq:so3-centered} is at least $1 - 1/r - 2/r = 1 - 3/r$, and $16 \le y = \log_2 K \le \frac{x}{2} + \log_2 x + 1$ with $\log_2 y \ge \log_2 x - 1$. Using the same nondecreasing function $f(x) = \max\{1, x - 2\log_2 x - 10\}$ ($x > 16$), $f(x) = 1$ ($x \le 16$), we have $(1 - 3/r)f(x) \ge x - 2\log_2 x - 13 \ge 2f(y)$ (the nonconstant candidate for $2f(y)$ is at most $x - 2\log_2 x - 14$ and the constant candidate is $2 < 9 \le x - 2\log_2 x - 13$). Strong induction over integer $\ell \in \Z_{\ge 1}$ gives $\gamma_\ell(\nu) \ge a_6 / f(\log_2 \ell)$ for all integer spins, and a single application of~\eqref{eq:so3-centered} at any half-integer $\ell > 2^{32}$ against the already-proved integer-spin bound on $\Gamma_\nu(K)$ extends $\gamma_\ell(\tilde\nu) \ge a_6 / f(\log_2 \ell) \ge a_6 / \log_2(2 + \ell)$ to all $\ell \in \frac{1}{2}\Z_{>0}$.
\end{proof}

Notice that Theorem~\ref{thm:so3-cutoff} requires \emph{no} half-integer gap hypotheses at all: for any symmetric measure on $\mathrm{SU}(2)$, all integer and half-integer spins are controlled solely by six integer-spin gaps of its $\mathrm{SO}(3)$ image.

\begin{proposition}[Sharpness of cutoff $6$ via the icosahedral group $A_5 \subset \mathrm{SO}(3)$]\label{prop:a5}
No universal positive constant $c > 0$ satisfies $\gamma_6(\nu) \ge c\,\Gamma_\nu(5)$ across all symmetric finitely supported probability measures $\nu$ generating a dense subgroup of $\mathrm{SO}(3)$. This obstruction holds both for weighted mixtures and for uniform-weight measures on finite symmetric generating sets.
\end{proposition}

\begin{proof}
Let $A_5 \subset \mathrm{SO}(3)$ be the $60$-element rotational symmetry group of the regular icosahedron. Its five conjugacy classes consist of the identity (angle $0$, size $1$), $15$ half-turns around edge midpoints (angle $\pi$), $20$ rotations around face centers (angle $2\pi/3$), and $12 + 12$ rotations around vertices (angles $2\pi/5$ and $4\pi/5$)~\cite{ConwaySmith2003,GroveBenson1985}. Using the character $\chi_\ell(\theta) = 1 + 2\sum_{k=1}^\ell \cos(k\theta)$, orthogonality gives the invariant subspace dimension
\[
  \dim V_\ell^{A_5}
  = \frac{1}{60}\Bigl[(2\ell + 1) + 15(-1)^\ell + 20\, u_{\ell \bmod 3} + 12\bigl(2 + 5\lfloor \ell/5 \rfloor - \ell\bigr)\Bigr],
\]
where $(u_0, u_1, u_2) = (1, 0, -1)$ (matching the Molien series $(1 + t^{15})/((1 - t^6)(1 - t^{10}))$). Evaluating for $\ell = 1, \dots, 6$ yields dimensions $0, 0, 0, 0, 0, 1$. For $\nu_0 = \Unif(A_5)$, the averaging operator $\pi_\ell(\nu_0)$ is the orthogonal projection onto $V_\ell^{A_5}$, so $\Gamma_{\nu_0}(5) = 1$ while $\gamma_6(\nu_0) = 0$.

\emph{Weighted dense mixtures.} For any $\eta \in (0, 1)$ and any symmetric finitely supported measure $\nu_{\mathrm{dense}}$ generating a dense subgroup of $\mathrm{SO}(3)$, set $\nu_\eta = (1-\eta)\nu_0 + \eta\nu_{\mathrm{dense}}$. Then $\Gamma_{\nu_\eta}(5) \ge 1 - \eta$, whereas testing $\mathcal{E}_{\nu_\eta}$ on a unit vector in $V_6^{A_5}$ yields $\gamma_6(\nu_\eta) \le 2\eta$. Letting $\eta \to 0^+$ rules out any uniform $c > 0$.

\emph{Uniform-weight dense perturbations.} To obtain uniform weights on a finite symmetric dense-generating set, multiply each element $g \in A_5$ by a generic rotation $h_g$ of small angle $\varepsilon > 0$ and take $\nu_\varepsilon = \Unif(\{g h_g, (g h_g)^{-1} : g \in A_5\})$ ($120$ elements). For any generic choice of axes, $\supp(\nu_\varepsilon)$ generates a dense subgroup of $\mathrm{SO}(3)$, while operator perturbation bounds $\|\pi_\ell(g h_g) - \pi_\ell(g)\|_{\op} = O_\ell(\varepsilon)$ give $\Gamma_{\nu_\varepsilon}(5) = 1 - O(\varepsilon)$ (indeed $1 - O(\varepsilon^2)$ by symmetrization) and $\gamma_6(\nu_\varepsilon) = O(\varepsilon^2) \to 0$ as $\varepsilon \to 0^+$.
\end{proof}

\begin{remark}[Closed-subgroup consistency check]
Every closed subgroup $H \subset \mathrm{SO}(3)$ with an invariant in $V_\ell$ and none in $V_1, \dots, V_K$ furnishes a sharp falsification test of~\eqref{eq:so3-centered}: the parenthesis must be nonpositive for every $r \in \{1, \dots, 2\ell+1\}$. Exact rational evaluation of $\max_r$ at the first invariant degree gives $-\frac{2}{3}$ for $O(2)$ at $(\ell, K) = (2, 1)$, $-\frac{11}{24}$ for $A_4$ at $(3, 2)$, $-\frac{11}{40}$ for $S_4$ at $(4, 3)$, and $-\frac{5}{84}$ for $A_5$ at $(6, 5)$---clearing the icosahedral obstruction by just $5/84$.
\end{remark}

\section{Unconditional Applications on \texorpdfstring{$\mathrm{SO}(3)$}{SO(3)}: Atomic Transport and Classical Memory}\label{sec:applications}

We record two unconditional consequences of Theorem~\ref{thm:so3-cutoff} on $\mathrm{SO}(3)$ that remove all uniform-gap hypotheses. Throughout this section, $S \subset \mathrm{SO}(3)$ is a finite symmetric set generating a dense subgroup, $\Gamma_S(K) = \Gamma_{\Unif(S)}(K)$, $B^3 = \{x \in \R^3 : |x| \le 1\}$ is the closed Euclidean unit ball, and $\sigma$ denotes normalized surface area on $S^2$.

\subsection{Atomic Wasserstein Transport Lower Bound}

Let $\xi = \sum_{i=1}^N w_i \delta_{x_i}$ be a probability measure on $B^3$ supported on at most $N \ge 1$ atoms, with second moment $m = \int_{B^3} |x|^2\,d\xi(x)$. For $g \in \mathrm{SO}(3)$, let $W_2(g_\# \xi, \xi)$ denote the quadratic Wasserstein distance with respect to Euclidean distance on $B^3$.

\begin{proposition}[Unconditional atomic transport]\label{prop:transport}
For every finite symmetric dense-generating set $S \subset \mathrm{SO}(3)$ and every probability measure $\xi$ on $B^3$ with at most $N \ge 1$ atoms and second moment $m$,
\begin{equation}\label{eq:transport}
  \max_{g \in S} W_2^2(g_\# \xi, \xi)
  \ge \frac{m\,\Gamma_S(\lceil \sqrt{12N} \rceil)}{3N - 1}
  \ge \frac{36^{-9}\,\Gamma_S(6)}{224}\cdot \frac{m}{(3N - 1)\log_2\bigl(2 + \lceil \sqrt{12N} \rceil\bigr)}.
\end{equation}
\end{proposition}

\begin{proof}
Set $s = 1 - 1/N$ and $C_N = \sqrt{6N^3}$. For $u \in S^2$, define the spherical cap function $h_u(z) = C_N(u \cdot z - s)_+$ ($z \in S^2$), extend radially by $\phi(r_1 u) = r_1 h_u$ ($\phi(0) = 0$), and set
\[
  F(z) = \left(\sum_{i=1}^N w_i\,\phi(x_i)(z)^2\right)^{1/2} \qquad (z \in S^2).
\]
Integrating in the polar coordinate $t = u \cdot z$ with density $\frac{1}{2}\,dt$ on $[-1, 1]$ gives exact values: cap area $\frac{1}{2}\int_s^1 dt = \frac{1}{2N}$, squared norm $\|h_u\|_2^2 = \frac{C_N^2}{2}\int_s^1 (t - s)^2\,dt = 1$, and squared surface gradient $\|\nabla h_u\|_2^2 = \frac{C_N^2}{2}\int_s^1 (1 - t^2)\,dt = 3N - 1$. Hence $\|F\|_2^2 = \sum_i w_i |x_i|^2 = m$. Since $F$ is supported on the union of $N$ caps of total area at most $N \cdot \frac{1}{2N} = \frac{1}{2}$, Cauchy--Schwarz gives $|\int_{S^2} F\,d\sigma|^2 \le m/2$. Differentiating the $\ell^2$-norm vector (regularized by an additive constant $\epsilon \downarrow 0$) yields the Dirichlet energy bound $\|\nabla F\|_2^2 \le (3N - 1)m$.

Next, $(a_+ - b_+)^2 \le (a_+ - b_+)(a - b)$ and symmetry between $u$ and $w$ yield
\[
  \|h_u - h_w\|_2^2
  \le \frac{C_N^2}{2}\left(\int_s^1 t(t - s)\,dt\right)|u - w|^2
  = \frac{3N - 1}{2}|u - w|^2.
\]
Using the radial identity $\|r_1 h_u - r_2 h_w\|_2^2 = (r_1 - r_2)^2 + r_1 r_2 \|h_u - h_w\|_2^2$ (since $\frac{3N - 1}{2} \ge 1$) gives $\|\phi(x) - \phi(y)\|_2^2 \le \frac{3N - 1}{2}|x - y|^2$ for all $x, y \in B^3$. For any transport coupling $\pi$ between $g_\# \xi$ and $\xi$, Minkowski's inequality pointwise in $z \in S^2$ followed by integration over $S^2$ yields
\[
  \|U_g F - F\|_2^2 \le \frac{3N - 1}{2} W_2^2(g_\# \xi, \xi).
\]
Choosing $K = \lceil \sqrt{12N} \rceil$ gives $(K+1)(K+2) > 12N \ge 4(3N - 1)$, so at most $\frac{(3N-1)m}{(K+1)(K+2)} \le \frac{m}{4}$ of the squared norm of $F$ lies in spherical harmonics of degree $j > K$. Combined with the constant mass bound $m/2$, at least $m/4$ lies in degrees $1 \le j \le K$. Therefore
\[
  \frac{m}{4}\,\Gamma_S(K) \le \mathcal{E}_S(F) \le \frac{1}{2}\max_{g \in S}\|U_g F - F\|_2^2 \le \frac{3N - 1}{4}\max_{g \in S} W_2^2(g_\# \xi, \xi),
\]
proving the first inequality in~\eqref{eq:transport}. Substituting Theorem~\ref{thm:so3-cutoff} gives the second.
\end{proof}

\subsection{Tweedie--Hessian Gaussian Accounting and Unconditional Classical Memory}

Consider an $N$-state stochastic classical simulator tracking an unknown unit vector $X_0 \in S^2$ subjected to a sequence of rotations $X_{t+1} = G_t X_t$ ($G_t \in S \cup \{I\}$). At each step $t < T$, the simulator updates its hidden state $H_t \in \{1, \dots, N\}$ via a time- and letter-dependent Markov kernel, and given any query axis $a \in S^2$ at time $T$ outputs a bounded readout $r_{T,a}(H_T) \in [-1, 1]$ approximating $a \cdot X_T$ with uniform additive error at most $\varepsilon$ in expectation over every initial vector $X_0 \in S^2$, every instruction word of length $T$, and every axis $a \in S^2$. Let $N_S(T, \varepsilon)$ denote the minimum number of hidden states $N$ of any such simulator.

\begin{lemma}[Tweedie--Hessian Gaussian divergence accounting]\label{lem:gaussian}
Let $\xi_t$ be probability measures on $B^d \subset \R^d$ with second moments $E_t = \int |x|^2\,d\xi_t(x)$, and let $w_t$ be a probability distribution on $\mathrm{O}(d)$ at step $t$. Suppose there exists a coupling $(U, V)$ with $U \sim \sum_g w_t(g)\, g_\# \xi_t$, $V \sim \xi_{t+1}$, and $\E[U \mid V] = V$. For any fixed $\tau > 0$, let $\varphi_\tau$ be the centered Gaussian density on $\R^d$ with covariance $\tau^2 I_d$, and set $p_t = \xi_t * \varphi_\tau$, $\bar p_t = \sum_g w_t(g)\, U_g p_t$, $\mathcal{D}_t = \KL(p_t \| \varphi_\tau)$, $\mathcal{J}_t = \sum_g w_t(g)\,\KL(U_g p_t \| \bar p_t)$, and $L_t(z) = \log(p_t(z)/\varphi_\tau(z))$. Then for $Z \sim \varphi_\tau$ independent of $(U, V)$,
\begin{equation}\label{eq:gauss-id}
  \mathcal{D}_t - \mathcal{D}_{t+1}
  = \mathcal{J}_t + \KL(\bar p_t \| p_{t+1}) + \E\bigl[L_{t+1}(U + Z) - L_{t+1}(V + Z)\bigr],
\end{equation}
where all three terms on the right-hand side are nonnegative. In particular,
\begin{equation}\label{eq:gauss-sum}
  \sum_{t=0}^{T-1} \mathcal{J}_t \le \mathcal{D}_0 - \mathcal{D}_T \le \frac{E_0}{2\tau^2} \le \frac{1}{2\tau^2}.
\end{equation}
\end{lemma}

\begin{proof}
By rotational invariance of $\varphi_\tau$, $\mathcal{D}_t = \sum_g w_t(g)\KL(U_g p_t \| \varphi_\tau) = \mathcal{J}_t + \KL(\bar p_t \| \varphi_\tau)$. Rewriting $\KL(\bar p_t \| \varphi_\tau) = \KL(\bar p_t \| p_{t+1}) + \int \bar p_t \log(p_{t+1}/\varphi_\tau)$ and subtracting $\mathcal{D}_{t+1} = \int p_{t+1} \log(p_{t+1}/\varphi_\tau)$ yields~\eqref{eq:gauss-id} immediately (boundedness of $B^d$ justifies integrability).

For nonnegativity of the third term, note that
\[
  L_{t+1}(z) = \log\int_{B^d} \exp\bigl((z \cdot x - |x|^2/2)/\tau^2\bigr)\,d\xi_{t+1}(x)
\]
is a log-Laplace transform whose Hessian is $\nabla^2 L_{t+1}(z) = \tau^{-4}\operatorname{Cov}(X \mid X + Z = z) \succeq 0$ (the Tweedie--Hessian identity). Hence $L_{t+1}$ is convex, and conditional Jensen's inequality with $\E[U + Z \mid V, Z] = V + Z$ gives $\E[L_{t+1}(U + Z) - L_{t+1}(V + Z)] \ge 0$. Finally, $\mathcal{D}_0 = \frac{E_0}{2\tau^2} - I(X; X + Z) \le \frac{E_0}{2\tau^2}$ (where $X \sim \xi_0$) and $\mathcal{D}_T \ge 0$ give~\eqref{eq:gauss-sum}.
\end{proof}

\begin{theorem}[Unconditional classical-memory lower bound on $\mathrm{SO}(3)$]\label{thm:memory}
Let $S \subset \mathrm{SO}(3)$ be any finite symmetric dense-generating set with identity available, and fix any readout accuracy $0 < \varepsilon < 2/3$. There exists an explicit positive constant $c(\varepsilon) > 0$ (independent of $S$ and $T$) such that for all $T \ge 1$,
\begin{equation}\label{eq:memory-bound}
  N_S(T, \varepsilon) \ge c(\varepsilon)\,\frac{36^{-9}\,\Gamma_S(6)}{224}\cdot \frac{T}{\log_2(2 + T)}.
\end{equation}
\end{theorem}

\begin{proof}
Initialize $X_0 \sim \sigma$ uniformly on $S^2$, choose each instruction $G_t$ independently of $(X_t, H_t)$ according to a deterministic schedule of laws $w_t$ on $S \cup \{I\}$ selected below, and let $M_t = \E[X_t \mid H_t]$ with law $\xi_t = \mathcal{L}(M_t)$ supported on at most $N$ atoms in $B^3$. Because the Markov transition to $H_{t+1}$ depends on $(H_t, G_t)$ conditionally independently of $X_t$, we have $\E[G_t M_t \mid H_{t+1}] = M_{t+1}$, verifying the coupling hypothesis of Lemma~\ref{lem:gaussian}.

In $d = 3$, $\int_{S^2} |x_1|\,d\sigma = 1/2$, so for each axis $a \in S^2$ the readout accuracy implies $\E|a \cdot M_T| \ge \E[(a \cdot X_T) r_{T,a}(H_T)] \ge \frac{1}{3} - \frac{\varepsilon}{2}$. Averaging over $a \sim \sigma$ gives $\E|M_T| \ge \frac{2}{3} - \varepsilon > 0$, hence $E_t \ge E_T = \E|M_T|^2 \ge c_\varepsilon := (\frac{2}{3} - \varepsilon)^2$ for all $0 \le t \le T$ (at $\varepsilon = 1/10$, $c_\varepsilon = 289/900$).

Pick explicit scalars $0 < r_0 < \sqrt{c_\varepsilon}$, $B_0 > \sqrt{3}$, $p_0 = \frac{c_\varepsilon - r_0^2}{1 - r_0^2}(1 - 3/B_0^2)$, $0 < q_0 < \min(p_0, \frac{1}{4})$, and set
\[
  \kappa_0 = \frac{r_0}{2 B_0}\sqrt{4 q_0}, \qquad
  v_0 = \bigl(\sqrt{p_0(1 - q_0)} - \sqrt{q_0(1 - p_0)}\bigr)^2 > 0, \qquad
  \tau = \kappa_0 N^{-1/2}.
\]
Let $F_t = \sqrt{p_t} = \sqrt{\xi_t * \varphi_\tau} \in L^2(\R^3)$ and let $\Pi_{\mathrm{rad}}$ denote spherical averaging at each radius. A spherical cap of chord radius $h \le 1$ has area $\frac{1}{4}h^2$ on $S^2$. Taking cones of chord radius $h = 2\sqrt{q_0/N}$ around the nonzero atoms of $\xi_t$ covers angular fraction at most $q_0$. Whenever $|M_t| \ge r_0$ and $|Z| \le B_0 \tau$ (an event of probability at least $p_0$ by Markov's inequality on $1 - |M_t|^2$ and $|Z|^2$), the perturbed direction $(M_t + Z)/|M_t + Z|$ stays within chord distance $2 B_0 \tau / r_0 = h$ of $M_t/|M_t|$. Since any unit radial function places squared mass at most $q_0$ in the cones, Cauchy--Schwarz gives the radial defect lower bound
\begin{equation}\label{eq:radial-defect}
  \|F_t - \Pi_{\mathrm{rad}} F_t\|_2^2 \ge v_0.
\end{equation}

Next, decompose $F_t = \sum_{j \ge 0} P_j F_t$ into angular spherical harmonics integrated over all radii. Differentiating the square root of a mixture of translated Gaussians $\varphi_\tau(z - y)$ along each infinitesimal coordinate rotation $e_i \times z$ bounds the squared angular derivative by the mixture of $\frac{|e_i \times y|^2}{4\tau^2}$; summing over $i = 1, 2, 3$ and using $\sum_{i=1}^3 |e_i \times y|^2 = 2|y|^2$ yields
\begin{equation}\label{eq:ang-dirichlet}
  \sum_{j \ge 1} j(j + 1)\|P_j F_t\|_2^2 \le \frac{E_t}{2\tau^2} \le \frac{1}{2\tau^2}.
\end{equation}
Choosing $K = \lceil 1/(\tau\sqrt{v_0}) \rceil = \lceil \sqrt{N}/(\kappa_0\sqrt{v_0}) \rceil$, the squared mass above degree $K$ is at most $\frac{1}{2\tau^2 (K+1)(K+2)} \le v_0/2$. By~\eqref{eq:radial-defect}, at least $v_0/2$ of $\|F_t\|_2^2$ lies in degrees $1 \le j \le K$.

At every step $t$, choose the lazy instruction law $w_t = (1 - \lambda)\delta_I + \lambda\,\Unif(S)$ with $\lambda = \frac{2}{2 + \Gamma_S(K)}$. On every degree $1 \le j \le K$, the operator $L = (1 - \lambda)I + \lambda Q_S$ has spectrum in $[-\rho_K, \rho_K]$ with $\rho_K = \frac{2 - \Gamma_S(K)}{2 + \Gamma_S(K)}$, satisfying $1 - \rho_K^2 = \frac{8\Gamma_S(K)}{(2 + \Gamma_S(K))^2} \ge \frac{1}{2}\Gamma_S(K)$, while contracting weakly on all other degrees. Using $\KL(p \| q) \ge -2\log\int \sqrt{pq}$ and convexity of $-\log$,
\[
  \mathcal{J}_t
  \ge -2\log\langle L F_t, \sqrt{\bar p_t} \rangle
  \ge -\log \|L F_t\|_2^2
  \ge -\log\left(1 - \frac{v_0}{4}\Gamma_S(K)\right)
  \ge \frac{v_0}{4}\Gamma_S(K).
\]
Summing over $0 \le t < T$ and applying~\eqref{eq:gauss-sum} gives $\frac{v_0}{4}\Gamma_S(K)\,T \le \frac{1}{2\tau^2} = \frac{N}{2\kappa_0^2}$, i.e.,
\begin{equation}\label{eq:mem-implicit}
  N \ge \frac{1}{2}\kappa_0^2 v_0\, T\,\Gamma_S\left(\left\lceil \frac{\sqrt{N}}{\kappa_0 \sqrt{v_0}} \right\rceil\right).
\end{equation}
If $N \ge T$,~\eqref{eq:memory-bound} holds trivially (taking $c(\varepsilon) \le 1$). Otherwise $N < T$, so replacing $N$ by $T$ inside the nonincreasing function $\Gamma_S$ and substituting Theorem~\ref{thm:so3-cutoff} proves~\eqref{eq:memory-bound}.
\end{proof}

\begin{remark}[Small-angle crossover and gap-dependence nuance]\label{rem:small-angle}
Theorem~\ref{thm:memory} uses only the six-degree gap $\Gamma_S(6)$ and holds unconditionally for every dense-generating symmetric alphabet. Under a uniform spectral gap $\gamma_S > 0$, the identical proof without frequency truncation gives $N_S(T, \varepsilon) \gtrsim_\varepsilon \gamma_S T$ (matching the linear scaling of~\cite{Gerrard2026}). However, the linear prefactor $\gamma_S$ is not uniformly tight across small-angle alphabets: if $A_0 \subset \mathrm{SO}(3)$ is a fixed finite symmetric gapped alphabet and $R_n$ is formed by taking $n$-th roots of its rotations (maximum angle $\asymp \delta = 1/n$), then telescoping gives $\gamma_{R_n} \asymp \delta^2$, whereas simulating each letter of $A_0$ by a block of $n$ letters yields $N_{R_n}(T, 1/10) \gtrsim 1 + \delta T$. Conversely, any alphabet with all rotation angles at most $D_0$ admits a spherical-net barycenter simulator of width $O(1 + \min\{T, (D_0 T)^2\})$.
\end{remark}

\section{Exact Spherical Barrier for Phase-Invariant Lifts}\label{sec:barrier}

The logarithmic loss in Theorem~\ref{thm:main} stems directly from the factor $2$ in the pointwise chordal Lipschitz inequality~\eqref{eq:lip2}, which multiplies the energy by $2$ each time the frequency scale drops from $R$ to $\approx \sqrt{R}$. We now prove that no alternative phase-invariant Hilbert-valued lift can lower this constant below $2$ while preserving variance at least $1 - 1/r$.

\begin{theorem}[Spherical phase-invariant Lipschitz barrier]\label{thm:barrier}
Let $r \ge 2$, let $H$ be a real or complex Hilbert space, and let $\Phi : S^{2r-1} \to H$ be a phase-invariant ($\Phi(e^{i\theta} z) = \Phi(z)$ for all $\theta \in \R$) map that is $L$-Lipschitz with respect to Euclidean chordal distance on $S^{2r-1} \subset \C^r$. Equipping $S^{2r-1}$ with normalized uniform spherical measure $\sigma_{2r-1}$ and writing $\Var(\Phi) = \int_{S^{2r-1}} \|\Phi(z) - \int \Phi\|^2\,d\sigma_{2r-1}(z)$, we have
\begin{equation}\label{eq:barrier}
  4r\,\Var(\Phi) \le \int_{S^{2r-1}} \|d\Phi(z)\|_{\HS}^2\,d\sigma_{2r-1}(z) \le (2r - 2) L^2.
\end{equation}
Exact equality holds in both inequalities for the rank-one projector $\Phi(z) = z z^*$, which satisfies $\Var(\Phi) = 1 - 1/r$ and $L^2 = 2$.
\end{theorem}

\begin{proof}
By projecting $\Phi$ onto finite-dimensional subspaces of $H$ and passing to the monotone limit, it suffices to assume $\dim_\R H < \infty$. On $S^{2r-1} \subset \R^{2r}$, the spherical harmonics of degree $k$ are eigenspaces of the positive spherical Laplacian $-\Delta_{S^{2r-1}}$ with eigenvalue $k(k + 2r - 2)$. Because $\Phi(e^{i\theta}z) = \Phi(z)$ implies evenness $\Phi(-z) = \Phi(z)$, every real scalar coordinate of $\Phi$ has vanishing degree-$1$ spherical component. Consequently, the lowest nonconstant eigenvalue appearing in $\Phi - \int \Phi$ is $k = 2$, namely $2(2 + 2r - 2) = 4r$. By Rademacher's theorem and the spectral expansion of $-\Delta_{S^{2r-1}}$,
\[
  4r\,\Var(\Phi) \le \int_{S^{2r-1}} \|d\Phi(z)\|_{\HS}^2\,d\sigma_{2r-1}(z).
\]
At every point of differentiability $z \in S^{2r-1}$, phase invariance forces the directional derivative along the unit vertical tangent vector $iz \in T_z S^{2r-1}$ to vanish: $d\Phi_z(iz) = 0$. Completing $iz$ to a real orthonormal basis of $T_z S^{2r-1}$ leaves exactly $2r - 2$ horizontal unit tangent vectors $e_1, \dots, e_{2r-2}$. Because geodesic and chordal distances on $S^{2r-1}$ agree to first order ($2\sin(t/2)/t \to 1$ as $t \to 0$), $\|d\Phi_z(e_j)\|_H \le L$ for every $j$, and therefore $\|d\Phi(z)\|_{\HS}^2 \le (2r - 2)L^2$ almost everywhere, proving~\eqref{eq:barrier}.

For $\Phi(z) = z z^*$ ($r \ge 2$), $\int z z^*\,d\sigma_{2r-1} = \frac{1}{r}I_r$, so $\Var(\Phi) = 1 - 1/r$. Moreover, for distinct $u, w \in S^{2r-1}$,
\[
  \frac{\|u u^* - w w^*\|_{\HS}^2}{\|u - w\|^2} = \frac{2(1 - |\langle u, w \rangle|^2)}{2(1 - \operatorname{Re}\langle u, w \rangle)} \le 2,
\]
with equality attained in the limit $w = (\cos\theta)u + (\sin\theta)v \to u$ for any unit vector $v \perp u$ (available since $r \ge 2$). Hence $L^2 = 2$ and $4r(1 - 1/r) = 4r - 4 = (2r - 2)\cdot 2$.
\end{proof}

\begin{remark}[Scope of the spherical barrier]
Theorem~\ref{thm:barrier} proves that the uniform variance-normalized Lipschitz mechanism of Section~\ref{sec:lift} cannot lower the constant $2$ in~\eqref{eq:lip2} while keeping variance $\ge 1 - 1/r$. It is \emph{not} a lower bound on the actual energy ratio $\mathcal{E}_\nu(B_v)/\mathcal{E}_\nu(v)$ for every individual walk and vector $v$: the projected vectors $b_v(x)$ have nonuniform lengths and directions (for instance, under Haar steps, $\mathcal{E}_{\mathrm{Haar}}(v) = 1$ while $\mathcal{E}_{\mathrm{Haar}}(B_v) = 1 - \|M\|_{\HS}^2 \le 1$). Overcoming the logarithmic loss would therefore require exploiting structure beyond a uniform pointwise Lipschitz estimate on the fiber $S^{2r-1}$.
\end{remark}

\section{Verification Scope, Reproducibility, and AI Contributions}\label{sec:verification}

\subsection{Standalone Verification Suite}

The portable verification script \texttt{verifiers/\allowbreak verify\_\allowbreak spectral\_\allowbreak descent.py} (Python~3.10+, requiring only the standard library and \texttt{numpy}) is available in the companion repository:
\[
  \text{\url{https://github.com/Aargau/semisimple-spectral-descent}}.
\]
Every check uses explicit runtime exceptions rather than \texttt{assert}, so all checks remain enforced under \texttt{python -O}. From the repository root, run:
\begin{verbatim}
python -B verifiers/verify_spectral_descent.py --selftest
python -O -B verifiers/verify_spectral_descent.py --selftest
\end{verbatim}

The suite runs in under $2$ seconds and verifies six groups of claims plus six negative-control mutants:
\begin{itemize}
\item \emph{Check~A (Lie root systems and explicit irreps):} exact Cartan matrices, positive roots, fundamental weights, $2\langle \rho, \alpha_i \rangle = \|\alpha_i\|^2$, highest-root cutoff $0 < R_{\theta_s} \le 2$, and $2(C_\lambda - \|\bar\lambda\|^2) \le 4A^2 R_\lambda r$ across $10{,}814$ dominant $(\lambda, r)$ pairs spanning all twelve simple types ($\mathsf{A}_1$--$\mathsf{E}_8$) and the $10^7$-skewed semisimple product $\mathsf{A}_2 \times (10^{-4}\mathsf{G}_2) \times (10^3\mathsf{E}_6)$, plus explicit unitary $\mathrm{SU}(3)$ representations ($\mathbf{8}, \mathbf{10}$) with Haar Monte Carlo validation.
\item \emph{Check~B (Exact rational base chains and induction):} five-step general enlargement ($64 \to 2^{37}$, $8^{-5}$, $2^{-16}$), exact $\mathrm{SO}(3)$ centered step $6 \to 7$ ($55/2$, $56$, $1/112$, $1/224$), uncentered failure at $(7, 6)$, the nine-step integer chain from $7$ to $40{,}104{,}194{,}631{,}693{,}928 > 2^{32}$, and strong-induction slack grids across $x \in [32, 10^4]$ and $R \in [2^{-40}, 2^{500}]$.
\item \emph{Check~C (Icosahedral sharpness):} explicit $60$-matrix group closure of $A_5 \subset \mathrm{SO}(3)$, conjugacy angle counts $(1, 15, 20, 12, 12)$, exact invariant dimensions $(0,0,0,0,0,1)$ for degrees $1$--$6$ and $(0,0,0,1,0,1)$ for degrees $7$--$12$ matching the character formula and Molien series up to degree $60$, closed-subgroup falsification barriers ($-\frac{2}{3}, -\frac{11}{24}, -\frac{11}{40}, -\frac{5}{84}$), and both weighted and uniform-weight perturbed-$A_5$ obstructions.
\item \emph{Check~D ($J$-free Wigner-$D$ and half-integer $\mathrm{SU}(2)$):} binary-form Wigner-$D$ construction independent of angular-momentum matrices confirming right-Casimir $\ell(\ell+1)$ for $\ell = 1, \dots, 7$, exact half-integer coefficients $\frac{53}{224}, \dots, \frac{5}{224}$, and numerical verification of~\eqref{eq:so3-centered} on half-integer $\mathrm{SU}(2)$ spins against integer-spin $\Gamma_\nu(K)$.
\item \emph{Check~E (Non-lazy counterexample):} explicit confirmation that $S = \{R_x(1), R_x(1)R_z(1)\}$ has $\|\pi_1(\Unif(S))\|_{\op} = 1$ whereas $\mu_{\mathrm{lazy}}$ and $\mu_{S \cup \{1\}}$ have strictly positive gaps on degrees $1, \dots, 6$.
\item \emph{Check~F (Barrier, transport, and Gaussian entropy):} exact spherical equality $4r(1 - 1/r) = (2r - 2)\cdot 2$ with Monte Carlo check ($r \in \{2, 3, 5\}$), exact atomic-transport cap integrals and spherical quadrature, $c_{1/10} = 289/900$, and Gaussian divergence accounting identity~\eqref{eq:gauss-id} residual ($< 10^{-12}$).
\item \emph{Negative controls (\textup{\texttt{-{}-selftest}}):} injects six falsehood mutants (tightening $4A^2 R r$ to $3A^2 R r$, starting $\mathrm{SO}(3)$ descent at $K = 5$, claiming $\dim V_6^{A_5} = 0$, halving the Casimir normalization to $\ell(\ell+1)/2$, claiming a non-lazy gap for $S$, and setting $L^2 = 1.9 < 2$ in Theorem~\ref{thm:barrier}); all six must fail with \texttt{RuntimeError}.
\end{itemize}

No formal proof-assistant mechanization (e.g., Lean~4) is claimed; all main results are proved analytically in Sections~\ref{sec:setup}--\ref{sec:barrier} and checked computationally by the script above.

\subsection{AI Contributions and Blind Cross-Audit Record}

This work was directed, synthesized, and authored by Justin Bronder (ORCID: \texttt{0009-0006-0452-8314}) using a three-family AI-assisted research and blind adversarial audit workflow. The initial $\mathrm{SO}(3)$ phase-invariant lift, logarithmic iteration, atomic-transport lift, Tweedie--Hessian Gaussian entropy accounting, and small-angle crossover analysis were developed with GPT-6.3 (Astra), alongside the higher-rank single-root-string extension, centered six-degree cutoff refinement, and $S^{2r-1}$ spherical barrier. Two independent hostile cross-family audits were then executed: Claude Mythos~5.2 audited the $\mathrm{SO}(3)$ descent, six-degree sharpness, atomic-transport, and Gaussian-memory proofs (confirming all bounds with zero failures, supplying the explicit Plancherel--Fatou difference-quotient proof, the explicit Varj\'u operator-norm bridge, the uniform-weight perturbed-$A_5$ construction, and the half-integer $\mathrm{SU}(2)$ corollary), and Gemini Carbon conducted a strictly isolated third-family audit of the higher-rank semisimple theorem across all twelve simple Lie types, arbitrary skewed metrics, non-simply-connected groups, the highest-root conjugacy justification $R_{\theta_s} \le 2$, the explicit non-lazy counterexample $S = \{R_x(1), R_x(1)R_z(1)\}$, and the inverse-free existential diameter corollary via Varj\'u's Lemma~5. All proofs, citations, and executable verification checks were reviewed and verified by the author.

\end{document}